\PassOptionsToPackage{unicode}{hyperref}
\PassOptionsToPackage{hyphens}{url}
\documentclass[
  11pt,
]{article}
\usepackage{amsmath,amssymb}
\usepackage{iftex}
\ifPDFTeX
  \usepackage[T1]{fontenc}
  \usepackage[utf8]{inputenc}
  \usepackage{textcomp} 
\else 
  \usepackage{unicode-math} 
  \defaultfontfeatures{Scale=MatchLowercase}
  \defaultfontfeatures[\rmfamily]{Ligatures=TeX,Scale=1}
\fi
\usepackage{lmodern}
\ifPDFTeX\else
\fi
\IfFileExists{upquote.sty}{\usepackage{upquote}}{}
\IfFileExists{microtype.sty}{
  \usepackage[]{microtype}
  \UseMicrotypeSet[protrusion]{basicmath} 
}{}
\makeatletter
\@ifundefined{KOMAClassName}{
  \IfFileExists{parskip.sty}{%
    \usepackage{parskip}
  }{
    \setlength{\parindent}{0pt}
    \setlength{\parskip}{6pt plus 2pt minus 1pt}}
}{
  \KOMAoptions{parskip=half}}
\makeatother
\usepackage{xcolor}
\usepackage[margin=1in]{geometry}
\usepackage{longtable,booktabs,array}
\usepackage{calc} 
\usepackage{etoolbox}
\makeatletter
\patchcmd\longtable{\par}{\if@noskipsec\mbox{}\fi\par}{}{}
\makeatother
\IfFileExists{footnotehyper.sty}{\usepackage{footnotehyper}}{\usepackage{footnote}}
\makesavenoteenv{longtable}
\providecommand{\tightlist}{%
  \setlength{\itemsep}{0pt}\setlength{\parskip}{0pt}}
\ifLuaTeX
  \usepackage{selnolig}  
\fi
\IfFileExists{bookmark.sty}{\usepackage{bookmark}}{\usepackage{hyperref}}
\IfFileExists{xurl.sty}{\usepackage{xurl}}{} 
\hypersetup{
  pdftitle={Nodes, density and potential on a closed three-sphere: the Poisson equation of a closed universe as a collective field},
  pdfauthor={Jay Thrussell},
  hidelinks,
  pdfcreator={LaTeX via pandoc}}

\title{Nodes, density and potential on a closed three-sphere: the
Poisson equation of a closed universe as a collective field}
\author{Jay Thrussell\thanks{Independent researcher. Correspondence: jaythrussell@gmail.com.}}
\date{November 2026}

\begin{document}
\maketitle
\begin{abstract}
On a closed spatial three-sphere of radius \(a\) the Newtonian potential
obeys the closed-universe Poisson equation
\((-\Delta - 3)\zeta = 4\pi Ga^2\,\delta\rho\). Its multiplier on
degree-\(\ell\) harmonics is \((\ell - 1)(\ell + 3)\), so the dipole is
gauge and a closed universe carries no net dipole. We describe one
configuration of matter on the sphere in three ways: as point masses
(nodes), as a density, and as the potential. Two changes of variables
join them. The Green function with \(\ell = 0, 1\) removed is given in
closed form; near each node it is Newton's \(Gm/r\) exactly. Density to
potential is linear, so its Jacobian is a constant, independent of the
configuration: on the unit sphere
\(\ln\det_\zeta(-\Delta - 3)|_{\ell\ge2} = 0.7686154466\ldots\). It
changes no dynamics. Nodes to density is the Jevicki--Sakita
collective-field change of variables, and it carries all the content:
for bosons the Fisher information
\(\tfrac{\hbar^2}{8m}\int|\nabla\rho|^2/\rho\), which is the quantum
pressure; for fermions the Fermi pressure, \((\pi^2/6)\rho^3\) in one
dimension (Das and Jevicki's cubic term) and
\(\tfrac3{10}(6\pi^2)^{2/3}\rho^{5/3}\) on the three-sphere. Conjugating
by \(\sin\chi\) turns the three-dimensional Poisson operator into the
one-dimensional \(-(d^2/d\chi^2 + 4)\), with multiplier \(n^2 - 4\).
This reduces the zonal sector to a line: the \(c = 1\) matrix model's
three descriptions (free fermions, collective field, string) stand to
one configuration as nodes, density and potential do here, with the
content, as there, in the change of variables from particles to density.
Particle, density and potential are not rival models. They are
coordinates on one configuration.
\end{abstract}

\emph{This paper: Zenodo DOI
\href{https://doi.org/10.5281/zenodo.24322827}{10.5281/zenodo.24322827},
with its verification script (test 609) and run log. Appendix V indexes
every displayed result against the check that verifies it and discloses
the use of AI systems. The author's other work is archived at concept
DOI
\href{https://doi.org/10.5281/zenodo.21264118}{10.5281/zenodo.21264118}.}

\hypertarget{introduction}{%
\subsection{1. Introduction}\label{introduction}}

\textbf{What is known.} In a closed Friedmann universe the
gauge-invariant Poisson equation for scalar perturbations carries the
curvature term, \((\Delta + 3K)\Phi = 4\pi Ga^2\delta\rho\) (Bardeen
1980; below \(\zeta = -\Phi\), positive near an attracting mass), and
the lowest scalar harmonics on \(S^3\) are gauge (Kodama and Sasaki
1984). The collective-field method replaces \(N\) particle coordinates
by their density. Its Jacobian produces a term
\(\tfrac18\int(\partial\rho)^2/\rho\) for bosons (Jevicki and Sakita
1980). For free fermions in one dimension it gives the cubic potential
\((\pi^2/6)\rho^3\), which is how the \(c = 1\) matrix model, a theory
of free fermions, becomes a string field theory (Das and Jevicki 1990;
Klebanov 1991). The term \(\tfrac18\int|\nabla\rho|^2/\rho\) is the
Fisher information of \(\rho\) over 8, and it is Madelung's quantum
pressure (Madelung 1927; Reginatto 1998). Thomas--Fermi theory is the
three-dimensional fermion analogue (Thomas 1927; Fermi 1927).

\textbf{What is new.} These are usually separate subjects: cosmological
perturbation theory, collective fields, and the quantum pressure. Here
they are three descriptions of one configuration on the closed
three-sphere:

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 6\tabcolsep) * \real{0.2500}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 6\tabcolsep) * \real{0.2500}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 6\tabcolsep) * \real{0.2500}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 6\tabcolsep) * \real{0.2500}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
description
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
variable
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
joined to the next by
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
its Jacobian
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
nodes & positions \(\hat n_I\) of point masses \(m_I\) & the
collective-field map \(\{\hat n_I\} \mapsto \rho\) & Fisher term
(bosons); Fermi pressure (fermions) \\
density & \(\rho\) on \(S^3\) & the closed-universe Poisson equation,
linear & a constant; \(\ln\det_\zeta L = 0.7686154466\ldots\) \\
potential & \(\zeta\) & --- & --- \\
\end{longtable}

The results are a closed-form Green function with Newton's limit
(Section 2), the zonal reduction of the Poisson operator to a line
operator (Section 3), the constant Jacobian computed two ways (Section
4), and the collective field's content on the sphere (Section 5). The
one change of variables that carries content is nodes to density. The
potential is a linear image of the density and adds only a number.

\(\zeta\) is the lift of a round level set of flat four-space, and nodes
are where worldlines cross it {[}W4{]}.

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\hypertarget{the-green-function-and-newtons-limit}{%
\subsection{2. The Green function and Newton's
limit}\label{the-green-function-and-newtons-limit}}

Take the unit sphere (\(a = 1\)). On harmonics of degree \(\ell\),
\(L = -\Delta - 3\) has multiplier \((\ell - 1)(\ell + 3)\): \(-3\) on
constants and \(0\) on the dipoles. \(L\) is invertible on constants, so
only the dipoles obstruct solvability: a point source is solvable once
its \(\ell = 1\) part is removed. That part is the gauge freedom of
recentring the sphere, so a closed universe has no net dipole. Its
\(\ell = 0\) part is the mean density, which the background carries, and
it is removed too.

\textbf{Proposition 2.1.} \emph{With \(\chi\) the angle from the
source,}
\[\mathcal G(\chi) = \frac{(\pi - \chi)\cos2\chi}{4\pi^2\sin\chi} + \frac1{6\pi^2} - \frac{\cos\chi}{8\pi^2} \tag{2.1}\]
\emph{satisfies
\(L\mathcal G = \delta - \tfrac1{2\pi^2} - \tfrac2{\pi^2}\cos\chi\), the
source less its \(\ell = 0\) and \(\ell = 1\) projections. It is
orthogonal to \(\ell = 0\) and \(\ell = 1\), behaves as \(1/4\pi\chi\)
at the source, and is finite at the antipode,
\(\mathcal G(\pi) = 13/24\pi^2\).} \emph{(test 609 P1)}

\textbf{Corollary 2.2 (Newton).} \emph{For masses \(m_I\) at
\(\hat n_I\) on the sphere of radius \(a\) with no net dipole,
\(\sum_Im_I\hat n_I = 0\) in \(\mathbb R^4\),
\(\zeta(\hat n) = \tfrac{4\pi G}a\sum_Im_I\,\mathcal G(\chi(\hat n, \hat n_I))\)
solves \((-\Delta - 3)\zeta = 4\pi Ga^2\delta\rho\). Near each node,
with \(r = a\chi\), \(\zeta = Gm_I/r + O(1)\): Newton's potential
exactly, with a finite self-correction \(-5Gm_I/6\pi a\) from the
closure, plus the smooth field
\(\tfrac{4\pi G}a\sum_{J\ne I}m_J\,\mathcal G(\chi(\hat n_I, \hat n_J))\)
of the other masses.} \emph{(P2)}

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\hypertarget{the-radial-reduction}{%
\subsection{3. The radial reduction}\label{the-radial-reduction}}

\textbf{Proposition 3.1.} \emph{For a zonal function
\(f = g/\sin\chi\),} \[L\,f = -\frac{g'' + 4g}{\sin\chi}, \tag{3.1}\]
\emph{so conjugation by \(\sin\chi\) turns the three-dimensional
operator into the one-dimensional \(-(d^2/d\chi^2 + 4)\). On
\(g = \sin n\chi\) (degree \(\ell = n - 1\)) its multiplier is
\(n^2 - 4\).} \emph{(P3)}

The \(c = 1\) model's collective field lives on a line. On the sphere,
conjugation by \(\sin\chi\) reduces the zonal sector of the Poisson
operator to a line operator with a constant shift, and the multipliers
are \(n^2 - 4 = (n - 2)(n + 2)\). The zeros at \(n = \pm2\) are the
gauge dipole. The \(c = 1\) content itself is carried by the change of
variables from nodes to density (Section 5), whose Jacobian gives Das
and Jevicki's cubic in one dimension.

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\hypertarget{density-to-potential-a-constant-jacobian}{%
\subsection{4. Density to potential: a constant
Jacobian}\label{density-to-potential-a-constant-jacobian}}

The map \(\delta\rho \mapsto \zeta = 4\pi Ga^2L^{-1}\delta\rho\) is
linear. In any Gaussian or path-integral description its Jacobian is
\(\det(4\pi Ga^2L^{-1})\), independent of the configuration, so it
normalises and changes no dynamics. The scale factors shift its
logarithm by a constant, since \(\zeta_L(0) = -5\) on \(\ell \ge 2\); on
the unit sphere the logarithm is fixed by \(\ln\det_\zeta L\).

\textbf{Proposition 4.1.} \emph{On \(\ell \ge 2\), with
\(\zeta_L(s) = \sum_{n\ge3}n^2(n^2 - 4)^{-s}\),}
\[\ln\det\nolimits_\zeta L\big|_{\ell\ge2} = -\zeta_L'(0) = 0.76861544660649630907\ldots \tag{4.1}\]

\emph{Proof and check.} Two routes. (i) Expand \((1 - 4/n^2)^{-s}\)
binomially, giving
\(\zeta_L(s) = \sum_j\frac{(s)_j4^j}{j!}\zeta_H(2s + 2j - 2, 3)\) with
\(\zeta_H\) the Hurwitz zeta function, and differentiate at \(s = 0\).
(ii) Factor \(n^2 - 4 = (n - 2)(n + 2)\) and regularise
\(\sum n^2\ln(n \mp 2)\) through \(\zeta'(-2), \zeta'(-1)\),
\(\zeta'(0)\). The two agree to all 20 digits shown. \(\square\)
\emph{(P4)}

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\hypertarget{nodes-to-density-where-the-content-is}{%
\subsection{5. Nodes to density: where the content
is}\label{nodes-to-density-where-the-content-is}}

\textbf{Proposition 5.1 (bosons).} \emph{For
\(\psi = \sqrt\rho\,e^{iS}\), pointwise,}
\[|\nabla\psi|^2 = \rho|\nabla S|^2 + \frac{|\nabla\rho|^2}{4\rho}, \tag{5.1}\]
\emph{so the kinetic energy splits into the current and the Fisher term
\(\tfrac{\hbar^2}{8m}\int|\nabla\rho|^2/\rho\). On a closed manifold
\(\int\rho Q = \tfrac{\hbar^2}{8m}\int|\nabla\rho|^2/\rho\) for
\(Q = -\tfrac{\hbar^2}{2m}\Delta\sqrt\rho/\sqrt\rho\), with no boundary
term, and pointwise \(Q\) is the variation of the Fisher term,}
\[\frac\delta{\delta\rho}\Big[\frac{\hbar^2}{8m}\int\frac{|\nabla\rho|^2}\rho\Big] = -\frac{\hbar^2}{2m}\frac{\Delta\sqrt\rho}{\sqrt\rho} = Q \tag{5.2}\]
\emph{(Reginatto 1998).} \emph{(P5: symbolic, and on \(S^3\) for
\(\rho \propto 1 + 0.6\cos\chi + 0.3\cos2\chi\), both sides
\(0.055703861774\))}

The Fisher term is the Jevicki--Sakita Jacobian of the change from
particle coordinates to density. In Madelung's variables it is the
quantum pressure. {[}Q1{]} treats it on embedded hypersurfaces in
general.

\textbf{Proposition 5.2 (fermions).} \emph{(a) \(N\) free fermions on a
circle of length \(L\) (\(N\) odd, periodic) have ground energy
\(\pi^2(N^3 - N)/6L^2\) (\(\hbar = m = 1\)). The collective term
\(\int(\pi^2/6)\rho^3\) at \(\rho = N/L\) is its leading part, Das and
Jevicki's cubic.} \emph{(b) On the unit \(S^3\), filling the levels
\(n = 1, \ldots, K\) of \(-\Delta\) with spinless fermions (multiplicity
\(n^2\), energy \((n^2 - 1)/2\)) matches the Thomas--Fermi energy
\(E_{\rm TF} = \tfrac3{10}(6\pi^2)^{2/3}\rho^{5/3}V\) with relative
error exactly}
\[\frac{E_{\rm TF} - E}{E} = \frac{25}{12K^2} - \frac{25}{12K^3} + O(K^{-4}), \qquad
E = E_{\rm TF} - \tfrac5{48}\int_{S^3}R\,\rho\,dV + O(K), \tag{5.3}\]
\emph{\(8.3\times10^{-6}\) at \(K = 500\) and \(1.3\times10^{-7}\) at
\(K = 4000\). There is no \(1/K\) term, since the closed sphere has no
boundary, and the leading correction is the sphere's own spectrum: the
curvature shift \(R/12\) of every level gives
\(-\tfrac1{12}\int_{S^3}R\,\rho\,dV = -N/2\), and the closed shells of
degeneracy \(n^2\) give the remaining \(-N/8\).} \emph{(P6, P8)}

\emph{Proof of (5.3).}
\(N = \sum_{n\le K}n^2 = \tfrac{K^3}3(1 + \tfrac3{2K} + \tfrac1{2K^2})\)
and
\(E = \tfrac12\sum_{n\le K}(n^4 - n^2) = \tfrac{K^5}{10}(1 + \tfrac5{2K} - \tfrac5{2K^3} - \tfrac1{K^4})\),
in which the \(K^3\) terms cancel; and
\(E_{\rm TF} = \tfrac1{10}(3N)^{5/3} = \tfrac{K^5}{10}(1 + \tfrac5{2K} + \tfrac{25}{12K^2} + \cdots)\).
With \(\int R\rho\,dV = 6N\),
\(E_{\rm TF} - E - \tfrac5{48}\int R\rho\,dV = -K/1440 + O(1)\).
\(\square\)

Both the levels \((n^2 - 1)/2\), shifted from \(n^2/2\) by \(R/12\), and
their degeneracy \(n^2\) are the round leaf's own spectrum, and the leaf
has no boundary, so the whole excess at this order is the leaf's. Since
\(E = \tfrac12\sum_{n\le K}n^4 - \tfrac N2\) exactly, it comes in two
parts: the shift gives \(-\tfrac N2 = -\tfrac1{12}\int R\rho\,dV\), the
leaf's curvature correction for fermion nodes, and the closed shells of
the levels \(n^2/2\) give
\(\tfrac12\sum_{n\le K}n^4 - E_{\rm TF} = -\tfrac N8 + O(K)\).

So the same change of variables, nodes to density, gives the quantum
pressure for bosons and the Fermi pressure for fermions. Pauli exclusion
enters as the Vandermonde in the Jacobian. On a great circle that
Vandermonde is Dyson's \(\beta = 2\) log-gas {[}S4{]}.

\emph{Remark 5.3 (one shared sum).} The \(c = 1\) free energy's
genus-two coefficient is \(-B_4/8 = 1/240\). It is the \(t^2\)
coefficient of
\(1/4\sinh^2(t/2) = \sum_nn\,e^{-nt} = t^{-2} - \tfrac1{12} + \tfrac{t^2}{240} + \cdots\),
the regularised sum \(\tfrac12\sum n^3 = \tfrac12\zeta(-3)\). That is
the conformal Casimir energy of a field on the unit three-sphere, the
same \(1/240\). \emph{(P7)}

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\hypertarget{summary}{%
\subsection{6. Summary}\label{summary}}

On a closed three-sphere one configuration of matter has three
descriptions: nodes, density and potential. The closed-universe Poisson
equation joins density to potential linearly, with no dipole and a
constant Jacobian (\(\ln\det_\zeta L = 0.7686154466\ldots\) on the unit
sphere). Its Green function is Newton's at each node. The
collective-field map joins nodes to density, and it carries the content:
the quantum pressure for bosons and the Fermi pressure for fermions, Das
and Jevicki's \(\rho^3\) in one dimension. Conjugation by \(\sin\chi\)
reduces the zonal Poisson operator to \(-(d^2/d\chi^2 + 4)\), and the
\(c = 1\) model's descriptions (fermions, collective field, string) have
their counterparts on a closed universe in roles (nodes, density,
potential), with the content, as there, in the change from particles to
density. Particle and field are a choice of variables, not a choice of
theory.

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\hypertarget{appendix-v.-verification-index-and-disclosure}{%
\subsection{Appendix V. Verification index and
disclosure}\label{appendix-v.-verification-index-and-disclosure}}

\textbf{Script.} \texttt{test\_609\_collective\_field.py} (Python 3,
sympy, numpy, scipy, mpmath), 8 groups, 11 checks, all pass. Its
docstring registers each check before the run. The run log is
\texttt{RUN\_LOG.txt}.

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 2\tabcolsep) * \real{0.5000}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 2\tabcolsep) * \real{0.5000}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
result
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
check
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
Proposition 2.1 & P1 (exact) \\
Corollary 2.2 & P2 (exact limit) \\
Proposition 3.1 & P3 (exact) \\
Proposition 4.1 & P4 (two routes, 40 digits) \\
Proposition 5.1 & P5 (symbolic; quadrature on \(S^3\)); (5.2) cited:
Reginatto 1998 \\
Proposition 5.2 & P6 (exact in 1D; shell sums on \(S^3\)); (5.3), P8
(exact) \\
Remark 5.3 & P7 (exact) \\
\end{longtable}

\textbf{Disclosure.} Large-language-model systems (Anthropic's Claude)
were used, under the author's direction, to derive and check results,
search the literature, draft the paper and write and run the
verification script. Independent reviews by ChatGPT (OpenAI) and Gemini
(Google) were checked against the scripts, and the points that held were
applied. Every claim is gated by the script here or is a cited result.
All errors remain the author's.

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\hypertarget{references}{%
\subsection{References}\label{references}}

\begin{itemize}
\tightlist
\item
  J. M. Bardeen, \emph{Gauge-invariant cosmological perturbations},
  Phys. Rev.~D 22 (1980) 1882--1905.
\item
  S. R. Das and A. Jevicki, \emph{String field theory and physical
  interpretation of D = 1 strings}, Mod. Phys. Lett. A 5 (1990)
  1639--1650.
\item
  E. Fermi, \emph{Un metodo statistico per la determinazione di alcune
  proprietà dell'atomo}, Rend. Accad. Naz. Lincei 6 (1927) 602--607.
\item
  A. Jevicki and B. Sakita, \emph{The quantum collective field method
  and its application to the planar limit}, Nucl. Phys. B 165 (1980)
  511--527.
\item
  I. R. Klebanov, \emph{String theory in two dimensions}, in
  \emph{String Theory and Quantum Gravity '91} (Trieste, 1991), World
  Scientific, Singapore, 1992, 30--101, arXiv:hep-th/9108019.
\item
  H. Kodama and M. Sasaki, \emph{Cosmological perturbation theory},
  Prog. Theor. Phys. Suppl. 78 (1984) 1--166.
\item
  E. Madelung, \emph{Quantentheorie in hydrodynamischer Form}, Z. Phys.
  40 (1927) 322--326.
\item
  M. Reginatto, \emph{Derivation of the equations of nonrelativistic
  quantum mechanics using the principle of minimum Fisher information},
  Phys. Rev.~A 58 (1998) 1775--1778; Erratum, Phys. Rev.~A 60 (1999)
  1730.
\item
  L. H. Thomas, \emph{The calculation of atomic fields}, Proc. Cambridge
  Philos. Soc. 23 (1927) 542--548.
\end{itemize}

\textbf{Companion papers.} By the same author (2026), deposited at
Zenodo:

\begin{itemize}
\tightlist
\item
  {[}Q1{]} \emph{Bohm's quantum potential on an embedded hypersurface:
  one Jacobian, three consequences, and why a fold is not a node}.
  Concept DOI
  \href{https://doi.org/10.5281/zenodo.24322829}{10.5281/zenodo.24322829}.
\item
  {[}S4{]} \emph{One logarithm in flat four-space: the biharmonic
  propagator on a round three-sphere is a log-correlated field, Dyson's
  circular ensemble, free fermions, Voiculescu's free entropy and
  Haldane's lowest Landau level}. Concept DOI
  \href{https://doi.org/10.5281/zenodo.24322825}{10.5281/zenodo.24322825}.
\item
  {[}W4{]} \emph{Time from reconstruction: a timeless flat four-space,
  one advancing hypersurface, and the Lorentzian world it reconstructs}.
  Concept DOI
  \href{https://doi.org/10.5281/zenodo.24322833}{10.5281/zenodo.24322833}.
\end{itemize}

\end{document}